\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{163952}
\definecolor{sea}{HTML}{006F71}
\definecolor{rust}{HTML}{A24221}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\input{glyphtounicode}
\hypersetup{pdftitle={The Price of Conservation in Circulation Recovery},
 pdfauthor={Justin Candler},pdfsubject={Sharp minimax error bounds for constrained flow estimates},
 pdfkeywords={optimal recovery, circulations, largest bond, Jung constant, total unimodularity}}
\newtheorem{thm}{Theorem}\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\norm}[1]{\left\|#1\right\|_\infty}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\textsc{doi} #1}}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{title}
\vspace*{0.46in}
\begin{center}
{\fontsize{24.88}{29}\selectfont\bfseries The Price of Conservation\\[3pt]in Circulation Recovery\par}
\vspace{23pt}
{\large Justin Candler\par}
\vspace{4pt}
{\itshape Nous Research \& Technologies\par}
\vspace{10pt}
26 December 2026
\end{center}
\vspace{22pt}
\begin{center}\begin{minipage}{0.90\linewidth}
\centerline{\large\bfseries Abstract}\medskip\setlength{\parindent}{1.3em}
\noindent
A network operator must estimate a flow from noisy readings. Taking the midpoint of each edge's possible range minimizes the largest edge error, but the resulting estimates can violate conservation. How much accuracy must the operator give up to return a balanced flow within capacity limits?

\smallskip
In a finite loopless multigraph with a cycle, a bond is an inclusion-minimal nonempty cut. Let $b$ be the largest bond size. With unit capacities and every edge observed to accuracy $\delta$, we prove that the exact worst-case error is $\min\{1,(2-2/b)\delta\}$. An interval feasibility test gives the upper bound. We route a family of flows on the two sides of a largest bond and exhibit one reading compatible with all of them. This proves sharpness and gives the Jung constant $1-1/b$ in the radius-to-diameter convention.

\smallskip
We next compare the optimal error under both constraints with the optimal error under conservation alone. Allowing heterogeneous tolerances, the sharp ratio over graphs of largest bond size $b$ is $2-2/(\lfloor b/2\rfloor+1)$. Four parallel edges can attain $4/3$, whereas the complete graph on four vertices incurs no additional cost despite having the same $b$. We extend the analysis to linear coordinate models and optimize the ratio for one weighted balance equation.
\end{minipage}\end{center}
\vfill
\begin{center}\begin{minipage}{0.90\linewidth}\small
\textit{Preprint.} Version 1.0 \quad $\cdot$ \quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\\[7pt]
\textit{Paper and reproducibility archive.} \href{https://doi.org/10.5281/zenodo.25669794}{10.5281/zenodo.25669794}
\end{minipage}\end{center}
\vspace*{8pt}
\clearpage
\setcounter{tocdepth}{1}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\bigskip
\section*{Two questions about the same readings}
A sensor reading specifies a set of possible flows. An estimate covers that set at radius $r$ if no edge of any possible flow differs from the estimate by more than $r$. We minimize this radius separately for each of three rules.
\begin{center}
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lll@{}}
\toprule
Output rule & Permitted estimates & Worst-case error\\
\midrule
Ambient & Any vector of edge values & $R_{\R^E}$\\
Conservative & Flows balanced at every vertex & $R_X$\\
Feasible & Balanced flows within all capacities & $R_K$\\
\bottomrule
\end{tabular}
\end{center}
\noindent\textbf{What does conservation cost?}
With unit capacities and uniform full sensing, conservative and feasible estimates achieve the same error. Theorem~\ref{main} compares that error with the ambient one on each fixed graph. The largest bond controls the answer, even when the graph has many more independent cycles.

\medskip
\noindent\textbf{What do capacities cost once conservation is required?}
Theorem~\ref{mixed} detects the extra error for a given design. Theorem~\ref{ratio} bounds the ratio across a class of graphs. Proposition~\ref{design} optimizes it for one balance equation when tolerances can vary freely.

\medskip
\noindent\textbf{Reading the proofs.}
Sections~\ref{model}--\ref{graph} give a self-contained graph argument. Section~\ref{regular} explains the linear algebra. The four-edge example in Section~\ref{examples} leads to the general penalty test in Section~\ref{penalty}. The last two sections separate mathematical implications from computational checks.
\clearpage
\section{Circulations and the recovery problem}\label{model}
\subsection{Why a midpoint can fail}
Consider three paths between two terminals. Measure each path current in the same direction. With no external injection, their sum must vanish. Suppose the readings give the intervals $[0,1]$, $[0,1]$ and $[-1,0]$. The three flows
\[
 (1,0,-1),\qquad (0,1,-1),\qquad (0,0,0)
\]
are all possible. Each endpoint of each interval occurs. The vector of midpoints $(1/2,1/2,-1/2)$ therefore achieves the smallest possible maximum error, $1/2$. Yet it reports a net outflow of $1/2$.

A balanced estimate $z$ covering all three flows at error $r$ must satisfy
\[
 z_1\ge 1-r,\qquad z_2\ge 1-r,\qquad z_3\ge-r.
\]
Adding gives $0\ge2-3r$. The estimate $(1/3,1/3,-2/3)$ attains $r=2/3$ on the entire compatible set. Thus a single reading can force a factor of $4/3$. The three lower bounds come from different possible flows. Their force comes from the decoder having to issue \emph{one} answer for that reading.

\subsection{Model and quantifiers}
Fix an orientation of a finite undirected loopless multigraph $G=(V,E)$. Signs refer to this orientation, so negative flows are allowed. Let $B$ be the incidence matrix with outgoing sign positive. A circulation has zero net flow at every vertex. Write
\[
 X=\ker B,\qquad K=\{x\in X:|x_e|\le u_e\},\qquad
 F_y=\{x\in K:|x_e-y_e|\le\delta_e,\ e\in S\}.
\]
Here $S\subseteq E$ is the measured set, $y\in\R^S$ is the reading, and all capacities $u_e$ and measured tolerances $\delta_e$ are finite and nonnegative. The \emph{fiber} $F_y$ contains the possible true flows. No probability distribution is assumed. Write $\mathcal D=\{y:F_y\ne\varnothing\}$ and $\norm{x}=\max_{e\in E}|x_e|$, with the empty maximum taken as zero.

For $Z=\R^E,X$ or $K$ and a nonempty bounded set $F$, define the local radius and global risk by
\begin{equation}\label{risk}
 \rho_Z(F)=\min_{z\in Z}\sup_{x\in F}\norm{x-z},\qquad
 R_Z=\inf_{D:\R^S\to Z}\sup_{y\in\mathcal D}\ \sup_{x\in F_y}\norm{x-D(y)}.
\end{equation}
For a fiber, the first optimization fixes the reading. The second chooses a rule for all readings before the worst one is known. A center exists because the objective is continuous and coercive on a closed set. Any rule has error at least the local minimum at each reading. Conversely, choose a minimizing center at each compatible reading and return zero elsewhere. No continuity or measurability condition couples these choices. Consequently
\[
 R_Z=\sup_{y\in\mathcal D}\rho_Z(F_y),\qquad
 R_{\R^E}\le R_X\le R_K .
\]
A feasible output lies in $K$. It need not belong to $F_y$, even on an exactly observed coordinate. Requiring agreement with the readings would define a fourth problem. For a general coordinate subspace $Y$ we use $R_Y$ in place of $R_X$. Throughout, the additive capacity penalty is $R_K-R_Y$. The ratio $R_K/R_Y$ is used only for $R_Y>0$.

\subsection{Conditional centers and earlier results}\label{prior}
Optimal recovery with bounded observation errors distinguishes the uncertainty at one datum from the worst error over all data \cite[Sec.~1]{EF}. Kacewicz, Milanese and Vicino \cite{KMV} made restrictions on the output space part of the optimization itself. Here the true flows always satisfy the same constraints. Changing the output rule changes the center of the uncertainty set, while leaving the set unchanged.

There is a close geometric precedent. Let $P_F$ be the smallest axis-aligned box containing $F$ and $A=\diam(F)/2$ in the maximum norm. For a linear manifold $Z$, Casini, Garulli and Vicino \cite[Theorem~1]{CGV} give
\begin{equation}\label{casini}
 \rho_Z(F)=\max\{A,\ \sup_{v\in P_F}\operatorname{dist}_\infty(v,Z)\}.
\end{equation}
The worst corner of the box need not be a possible flow. In the opening example the corner $(1,1,0)$ has distance $2/3$ from the balance plane, precisely the cost found above.

For completeness, the same formula holds for a nonempty closed convex $Z$ in finite dimensions, including $K$. Write $P_F=m+\prod_i[-a_i,a_i]$. A center of radius $r\ge A$ must lie in $Q_r=m+\prod_i[-(r-a_i),r-a_i]$. If such a center lies in $Z$, it covers the whole box. Conversely, if $Q_r$ misses $Z$, strict separation gives a vector $v\ne0$ with
\[
 \sup_{z\in Z}v\cdot z < \min_{q\in Q_r}v\cdot q
 = \max_{x\in P_F}v\cdot x-r\|v\|_1 .
\]
A maximizing corner then lies farther than $r$ from $Z$. This proves \eqref{casini}. The graph structure lets us identify which inequalities certify this distance, how large it can be, and when a single reading realizes the extremal configuration.

\section{From interval observations to a test on cuts}\label{test}
A proposed radius imposes an interval on each estimate. The only remaining question is whether the intervals admit a common balanced vector. We first reduce this question to the smallest cuts that can detect imbalance.

A bond is a minimal nonempty cut under inclusion. Inside a connected component it separates two connected shores. Orient it outward from either shore and let $s_e$ be the resulting sign relative to the fixed orientation. Use both orientations throughout. Maxima of empty nonnegative families are zero.

\begin{lem}[Signed interval test]\label{interval}
For $l\le h$, a circulation in $[l,h]$ exists exactly when every oriented bond has nonpositive sum of outward lower bounds, using $l_e$ on forward edges and $-h_e$ on reversed edges.
\end{lem}
\begin{proof}
Necessity follows by summing the balance equations. For sufficiency, work in each connected component. If a shore is disconnected, split it into connected parts. Their outward cuts partition the original cut, preserving signs. If the opposite shore is split, reverse the orientations of its parts. Each split decreases the number of crossing edges in every part, so the inequalities hold on all cuts. A cut with connected shores is minimal because retaining even one crossing edge keeps the component connected.

Write $z=l+f$ and require $Bf=-Bl=:q$ with $0\le f\le h-l$. Join a source to each positive supply vertex with capacity $q_v$ and each negative one to a sink with capacity $-q_v$. The total supply vanishes. By max-flow/min-cut \cite{FF}, the source arcs can be saturated precisely when $q(U)\le\sum_{e\ {\rm leaving}\ U}(h_e-l_e)$ for every $U$. Rearranging gives the lower-bound condition for the complementary shore. This derives the signed version of Hoffman's criterion directly. See Schrijver \cite[Sec.~4.5, Theorem~4.6]{H} for the signed circulation theorem.
\end{proof}

\begin{thm}[Local formula]\label{local}
For any nonempty compact $F\subseteq K$, let $L_e,H_e$ be the extrema in increasing order, $A=\frac12\max_e(H_e-L_e)$ and $M_e=\max_{x\in F}s_ex_e$ for the chosen bond. Then $\rho_{\R^E}(F)=A$ and
\[
 \boxed{\displaystyle \rho_K(F)=\max\left\{A,\ 
 \max_{\substack{C\ {\rm oriented\ bond}\\\varnothing\ne T\subseteq C}}
 \frac{\sum_{e\in T} M_e-\sum_{e\in C\setminus T} u_e}{|T|}\right\}.}
\]
For $\rho_X$ retain only $T=C$.
\end{thm}
\begin{proof}
Each coordinate requires $H_e-r\le z_e\le L_e+r$. The intervals first become nonempty at $r=A$, and their midpoints give the ambient claim. Intersecting with $[-u_e,u_e]$ leaves individual intervals nonempty precisely for $r\ge A$, since $F\subseteq K$. By Lemma~\ref{interval} the remaining tests are
$\sum_{e\in C}\max\{-u_e,M_e-r\}\le0$.
Expanding the sum as a maximum over independent branch choices gives the formula. The empty choice is automatic. Omitting the capacity bounds removes the constant branch.
\end{proof}

\paragraph{How to read the subset test.}
The set $T$ records the edges on which the need to cover possible flows supplies the lower bound. On the remaining edges, capacity supplies it. A positive numerator is the amount of outward imbalance left after using the full inward capacity of the complement. Only the $|T|$ covering terms can release that imbalance as $r$ increases. This is the source of the denominator. For the opening example $T=C$ and the three signed maxima are $1,1,0$.

\paragraph{Global computation.}
Set $c_e=\min(u_e,\delta_e)$ on $S$ and $c_e=u_e$ elsewhere. Half the difference of any two compatible states is in $X\cap[-c,c]$. Opposite points from this box share observation zero. Thus
\[
 R_{\R^E}=\max_{h\in X,\ |h|\le c}\norm h
 =\max_{e=ab}\min\{c_e,\lambda_{G-e}(a,b;c)\},
\]
where $\lambda_{G-e}(a,b;c)$ is the minimum capacity of a cut separating $a$ and $b$ after deleting $e$. Sending current on $e$ requires an equal return flow off $e$. Conversely a return flow closes the circulation. Bidirected arcs with cancellation realize signed capacities. In particular zero error is equivalent to acyclicity of the positive-$c$ support. The tree criterion is closely related to link observability in traffic networks \cite{Cast,He}. He uses a tree structure to infer unmeasured flows from selected exact counts. In the present signed, zero-injection model an edge of zero capacity also removes an unknown. An edge measured with positive tolerance can still carry a nonzero perturbation. Thus the forest test applies to the residual uncertainty, even when all edges are instrumented.

For each $(C,T)$ introduce $x^i\in K$ for $i\in T$, all sharing one observation $y$. Maximize the numerator in Theorem~\ref{local} with $M_i$ replaced by $s_i x^i_i$. This is a linear program. At fixed $y$ the copies can independently attain their extrema. Equivalently impose $|x^i_e-x^j_e|\le2\delta_e$ on measured coordinates for every pair, since intervals on a line with pairwise intersections meet. Compactness gives attainment. Taking the maximum of these values divided by $|T|$ and the ambient term computes the global risk. The family can be exponential. For a single observed fiber, coordinate extrema and a single center LP suffice.

\section{The sharp constant and its witnesses}\label{graph}
The local test suggests that only the number of active edges in one bond should matter. To prove sharpness we must make the coordinate extremes occur at the same reading without violating balance anywhere else in the graph.

\begin{thm}[Maximum bond]\label{main}
Let $G$ have a cycle and largest bond size $b$. For every nonempty compact $F\subseteq K$,
\[
 \rho_K(F)\le (2-2/b)A.
\]
With $u_e=1$, $S=E$, $\delta_e=\delta$ everywhere, the exact risks are
\[
 R_{\R^E}=\min(1,\delta),\qquad R_X=R_K=\min(1,(2-2/b)\delta).
\]
Forests have all risks zero.
\end{thm}
\begin{proof}
A cycle crosses a bond in at least two edges whenever it crosses it at all, and a fundamental tree cut can separate the ends of any cycle edge. Thus $b\ge2$. For a term with $k=|T|$, choose $i\in T$ and $x^i$ attaining $M_i$. Write $v^i_e=s_ex^i_e$. Subtracting its zero bond sum gives
\begin{equation}\label{identity}
 kW=\sum_{e\in T\setminus\{i\}}(M_e-v^i_e)
       -\sum_{e\in C\setminus T}(u_e+v^i_e)
 \le 2A(k-1),
\end{equation}
where $W$ is the quotient in Theorem~\ref{local}. Since $k\le b$, the bound follows. Full sensing gives $A\le\delta$ and the zero decoder caps the error at one. A unit current around a cycle scaled by $\min(1,\delta)$ gives the ambient lower bound at zero data.

Fix a largest bond with shores $U,V'$ in its component. Put
\[
 t=\min(1,2\delta(b-1)/b),\qquad d=t/(b-1).
\]
For each $i\in C$ put outward current $t$ at $i$ and $-d$ on every other crossing. These currents sum to zero. Fix a rooted spanning tree on each shore. Set all remaining non-tree edges to zero. Balance each subtree by sending the negative of its net outward crossing current on the edge to its parent. Subtracting child subtree equations verifies each vertex equation, including the roots by zero total. Other components carry zero.

Every resulting edge coordinate is a fixed signed subset sum of the crossing values. For a subset of size $m$ the only possible sums are $-md$ if $i$ is outside and $t-(m-1)d$ if inside. The empty and full sums vanish. Hence absolute values are at most $t$ and the range on every edge is at most $t+d\le2\delta$. Coordinate midpoints provide one observation for all $b$ states. For any covering $z\in X$ of radius $r$, each $s_i z_i\ge t-r$. Summing forces $r\ge t$. Finally a forest supports only zero by leaf removal.
\end{proof}

\begin{cor}[Rigidity and stability]\label{rigid}
Suppose $A>0$ and $b>2$. Equality in the local bound holds exactly when some oriented largest bond has the following property. For each $i$ there is a state reaching the outward maximum at $i$ and lying $2A$ below the outward maximum at every other bond edge. More generally, if
\[
 \rho_K(F)\ge (2-2/b-\varepsilon)A,\qquad
 0\le\varepsilon<2/[b(b-1)],
\]
there is a largest bond on which every such maximizing state at $i$ has total shortfall
$\sum_{e\ne i,\ e\in C}(2A-M_e+v^i_e)\le b\varepsilon A$.
\end{cor}
\begin{proof}
The threshold strictly exceeds $(2-2/(b-1))A\ge A$. Thus a maximizing term has $k=b$, forcing $T=C$. Subtract \eqref{identity} from $2A(b-1)$. Each shortfall is nonnegative. Conversely the stated exact pattern makes the quotient equal to the upper bound.
\end{proof}

For a nonzero normed space $Y$ we use the convention
\[
 J(Y)=\sup_{F\subseteq Y,\ 0<\diam F<\infty}
       \frac{\rho_Y(F)}{\diam F},\qquad
 \diam F=\sup_{x,x'\in F}\norm{x-x'} .
\]
The center belongs to $Y$ and can lie outside $F$. Since the ambient radius in maximum norm is half the diameter, a ratio to ambient error is twice the corresponding radius-to-diameter ratio.

\begin{cor}[Geometry and complexity]\label{junggraph}
In the radius-over-diameter convention the Jung constant of the nonzero space $(X,\norm{\cdot})$ is $1-1/b$. Computing the exact feasible minimax risk for full sensing at $\delta=1/2$ with unit capacities is NP-hard.
\end{cor}
\begin{proof}
Take closures of bounded sets of positive diameter and enclose them in a large capacity box. The upper bound follows from $\rho_X\le\rho_K$ and $2A=\diam F$. The finite family of the preceding proof at $\delta=1/2$ has diameter one and requires radius $1-1/b$ even in $X$. The risk at this noise level recovers $b=1/(1-R_K)$, so an exact algorithm solves Largest Bond \cite{D}. Acyclic instances can be handled separately. This argument transfers no constant-factor inapproximability to the radius.
\end{proof}

The general dimension bound for a normed space of dimension $q$ is $q/(q+1)$ \cite[Sec.~11]{AT}. Here $b\le q+1$ because a spanning forest can contain both shore trees and just one crossing edge, leaving $b-1$ chords. The distinction can be large. A bouquet of $q$ cycles has $b=2$, whereas $q+1$ internally disjoint paths between two terminals have a bond of size $q+1$ and dimension $q$. For the latter family the risk is $\min(1,2q\delta/(q+1))$.

\begin{cor}[Universal equality]\label{cactus}
The ambient and feasible risks agree for every capacity and observation box exactly on cactus graphs, where each edge lies on at most one simple cycle. Parallel pairs count as cycles.
\end{cor}
\begin{proof}
Three crossing edges of a bond, together with the shore trees, give two cycles sharing the first crossing edge. Conversely two distinct cycles sharing an edge yield three internally disjoint paths between two vertices. Indeed, take an excursion of the second cycle off the first with distinct endpoints on the first and its interior disjoint from it, and use the two arcs of the first. Extend a forest containing two disjoint connected shores of this three-path subgraph to a spanning tree of the component after adding one crossing edge. Each path was split once, with prefixes on one shore and suffixes on the other. The fundamental cut of the added edge contains all three crossings. Apply Theorem~\ref{main}, using $\delta=1/2$ for strictness.
\end{proof}

\section{A second proof through coordinate dependencies}\label{regular}

The Helly dimension $h$ of the unit ball is the smallest integer such that every family of its translates with empty intersection has a subfamily of at most $h+1$ members with empty intersection. Boltyanski and Martini's inequality \cite[Corollary 1]{BM}, as reported by Brandenberg and Gonz\'alez Merino \cite[Proposition 2.18]{BG}, gives $J\le h/(h+1)$ for the radius-over-diameter Jung constant, where $h$ is the Helly dimension of the unit ball. They note that the original is phrased through minimal dependence. We use the later statement because the full 2006 article was unavailable for direct comparison. The two-metric formulation reviewed in \cite[Sec.~18]{AT} allows different metrics for diameter and enclosure. Here both use the maximum norm, and we vary the set of allowed centers.

\paragraph{Coordinate model.}
Let $P$ be a real $m\times q$ matrix of full column rank, $q\ge1$, and put $Y=P\R^q$. Its rows are the coordinate functionals $p_i$. A \emph{circuit} here is a minimally dependent set of rows. In graph coordinates this will correspond to a bond, rather than a cycle. Let $k$ be the larger of two and the largest circuit size, using zero for an empty maximum. A matrix is totally unimodular (TU) if every square minor is $0$ or $\pm1$.

\paragraph{What the known theorem already gives.}
A translate of the unit ball in the image imposes two signed inequalities per coordinate. For a finite family, keep the strongest bound in each direction. If the intersection is empty, the minimal-support alternative in the proof below selects at most $k$ inequalities. For each pick one original translate attaining that bound. These translates already have empty intersection. Thus $h+1\le k$ even if the description has redundant rows. This directly recovers the upper bound for centers in the image from \cite[Proposition 2.18]{BG}. The same argument applies after removing redundant inequalities and can then improve the estimate.

Equality is also known in one graph family. For $b$ parallel paths, collapse each path to one edge. The unit ball is $T\cap(-T)$ for the simplex $T=\{x:\sum x_i=0,\ x_i\le1\}$. Balls of this kind attain Bohnenblust's bound $q/(q+1)$ by the characterization in \cite[Corollary 2.10]{BG}. What remains to be supplied is a lift of that simplex to every other graph and every totally unimodular matrix without increasing the diameter, together with the capacity constraint and the saturation threshold.

Minimal row dependencies are minimal-support vectors in $\ker P^\top$. For a TU representation their nonzero coefficients have equal absolute value after normalization, a classical property of regular subspaces \cite[Theorem~3.4 in the preprint]{ENV}. In the proof below the determinant argument also controls the coordinates outside the chosen circuit. This additional control lets us keep all witnesses inside the same observation box.

\begin{thm}[Coordinate dependencies]\label{tu}
For $K=Y\cap[-u,u]$ and nonempty $F\subseteq K$, one has
$\rho_K(F)\le(1-1/k)\diam F$. If $P$ is totally unimodular, the bound is sharp for unit capacities. For a TU matrix with unit capacities, under full sensing with common tolerance $\delta$,
\[
 R_Y=R_K=\min\{1,2(1-1/k)\delta\},\qquad J(Y)=1-1/k.
\]
\end{thm}
\begin{proof}
Replacing $F$ by its closure changes neither side, so take $F$ compact. Write $D=\diam F$. The inequalities on the unknown parameter $w$ of a center $Pw$ have the form $a_j w\ge h_j$. Each $a_j$ is a signed row. For each sign include the capacity inequality and the covering inequality, the latter with right side equal to the corresponding signed maximum minus $r$.

If infeasible, the finite linear alternative (Farkas' lemma) gives nonnegative multipliers with $\sum\lambda_j a_j=0$, $\sum\lambda_j=1$, and $\sum\lambda_j h_j>0$. Maximize this last expression on the compact multiplier polytope and take a vertex. Its positive support has nullity one for the signed dependence equation. Otherwise a nonzero dependence of coefficient sum zero allows small perturbations in both directions, contradicting extremality. Since the dependence space on this support is one-dimensional and every supported coefficient is positive, no proper subset is dependent. A repeated index gives support at most two. Hence the support size is at most $k$.

Let $T$ index the covering inequalities in the support and $W=\sum_{j\in T}\lambda_j$. There must be a covering inequality since capacities alone admit zero. Choose $i\in T$ with largest $\lambda_i$ and a point of $F$ maximizing its signed coordinate. Subtract the weighted evaluations there. Capacity terms contribute at most zero, and
\[
 0<\sum_j\lambda_j h_j\le (W-\lambda_i)D-Wr.
\]
This is impossible at $r=(1-1/k)D$, proving the upper bound. For $k=2$ opposite points on any unit direction give sharpness and the full-sensing formula.

Suppose now $k\ge3$ and $P$ is totally unimodular. Take a circuit of size $k$. Extend its first $k-1$ rows to a row basis $B_0$. In coordinates $PB_0^{-1}$ all minors are again $0,\pm1$. Indeed a minor in columns $I$ is, up to sign, the determinant ratio obtained by replacing the basis rows in positions $I$ by the selected rows, expanding along the unchanged identity rows. The omitted circuit row therefore uses every one of the first $k-1$ coordinates with coefficient $\pm1$ and no others. Changing coordinate signs is an isometry of the data model. Choose signs so the circuit relation is the sum of its signed coordinates equal to zero.

Set the remaining basis coordinates to zero. Every other row restricted to the first $k-1$ positions has its nonzero entries of one sign. A pair of opposite entries would give a minor of absolute value two with the omitted row. Thus every output coordinate is a signed subset sum of circuit coordinates. The spike construction of Theorem~\ref{main} applies with $k$ in place of $b$, and the same zero-sum obstruction proves the lower bound even for centers in $Y$. At $\delta=1/2$ its diameter is one. The upper bound on $J(Y)$ follows by enclosing each bounded set's closure in a large box.
\end{proof}

\paragraph{What the construction says about intersections.}\label{helly}
For a nonzero totally unimodular image the Helly dimension of its unit ball is exactly $k-1$, hence $b-1$ for a cyclic circulation space. Here the Helly dimension is the least $h$ for which any empty intersection of translates is witnessed by at most $h+1$ translates. The finite upper bound above extends to arbitrary families by compactness of a single translate.

For the reverse inequality, use the $k$ diameter-one witnesses from the proof, or two opposite points at distance one when $k=2$. Choose
\[
 1-1/(k-1)<r<1-1/k .
\]
The $k$ closed balls of radius $r$ about these points have no common point in $Y$. For any $m<k$ of them with $m\ge1$, the average of the $m$ centers lies in every chosen ball, since each distance to the average is at most $(m-1)/m$. Rescale to unit balls. Thus $k$ translates are necessary. This identifies the parameter in the classical bound directly from the same flow witnesses.

\paragraph{Graph specialization.}
Delete one incidence row per component. The remaining matrix $D$ is totally unimodular by expansion on a column with at most one nonzero entry, or by a vanishing sum of the rows if every column of the minor has two. A spanning forest gives an invertible square basis $D_T$ by leaf elimination. With the remaining columns $D_S$, the circulation parametrization stacks $-D_T^{-1}D_S$ above the identity. The same determinant replacement argument, transposed, proves total unimodularity. A dependence of coordinate rows is a vector in the row space of $D$, hence a potential difference. A nonzero potential difference contains in its support a nonempty cut obtained by thresholding between two unequal endpoint values. Every cut in turn is a potential difference. Minimal supports are therefore exactly bonds. This proves the cyclic case again without the interval test or the two-shore construction.

\paragraph{Coefficients outside this class.}
Cardinality alone cannot give equality for all representations. Without capacities the multiplier proof gives more than it was asked for. If every circuit relation $\sum c_ip_i=0$ satisfies $\max|c_i|\ge(1-\kappa)\sum|c_i|$ for some $\kappa\ge1/2$, then $J(Y)\le\kappa$. For a single relation it is exact.

\clearpage
\begin{prop}[Hyperplanes]\label{hyper}
Let $a\in\R^m$ be nonzero and suppose $Y=\{x\in\R^m:\sum a_ix_i=0\}$ is nonzero. In the maximum norm
\[
 J(Y)=\max\left\{\frac12,\ 1-\frac{\max_i|a_i|}{\sum_i|a_i|}\right\}.
\]
\end{prop}
\begin{proof}
Every relation among the coordinates of $Y$ is a multiple of $a$, which gives the upper bound. Opposite points give $1/2$. Write $\Sigma=\sum|a_i|$, let $a_q$ have largest absolute value and suppose $r=1-|a_q|/\Sigma>1/2$. Then $|a_q|<\Sigma/2$. Put $\theta_p=(\Sigma-|a_q|)/(\Sigma-|a_p|)\in[0,1]$ and let $s_i=\pm1$ with $a_is_i=|a_i|$. Define $x^p_i=s_ir$ for $i=p$ and $x^p_i=s_i(r-\theta_p)$ otherwise. Then $\sum_i a_ix^p_i=r\Sigma-\theta_p(\Sigma-|a_p|)=0$, and in each coordinate two of these points differ by at most one. If $z\in Y$ covers them with radius $\rho$, then $|a_p|r-a_pz_p\le|a_p|\rho$ for each $p$. Summation gives $\rho\ge r$.
\end{proof}

For the plane $(x,y,2(x+y)/3)$ the relation is proportional to $(2,2,-3)$ and $J=4/7$. The plane $(x,y,x+y)$ has the same row matroid and $J=2/3$. For the whole family $(x,y,a(x+y))$, $1/2\le a\le1$, put $c=2a/(1+2a)$. The unit-box risk for either output requirement is $\min(1,2c\delta)$. Indeed, three covering terms give the weighted bound $c$ and two or fewer give at most $1/2$, even with capacity terms present. The diameter-one triangle $0,(1,0,a),(0,1,a)$ has center $(s,s,2as)$ for $s=1/(1+2a)$. A center of radius $r$ needs both first coordinates at least $1-r$, forcing $r\ge2a(1-r)$. Subtract the displayed center and scale by $\min(2\delta,1/c)$ to obtain admissible states sharing their coordinate midranges.

\paragraph{Feasibility outside this class.}
For totally unimodular coordinates with unit capacities and common full-sensing tolerance, $R_Y=R_K$. This equality uses the hypothesis. Take coordinates $(x,y,z,(x+y+z)/2)$ with unit capacities, full sensing and $\delta=1/4$. Its relation has weights $(1,1,1,2)/5$, so $J(Y)=3/5$ and $R_Y\le2\delta J(Y)=3/10$. The states with $(x,y,z)=(1,\frac12,\frac12)$ and its permutations all have last coordinate one and share the reading $(\frac34,\frac34,\frac34,1)$. A feasible center satisfies $x+y+z\le2$, while covering requires each of the three entries to be at least $1-r$. Thus $R_K\ge1/3$. The constraint that the output be admissible is not a formality in the general theorem.

\section{When better sensing changes the penalty}\label{examples}
\subsection{How an exact reading creates a gap}\label{pair}
Take four parallel edges with unit capacities. Orient the last edge oppositely, so $x_1+x_2+x_3=x_4$. Give the first three readings tolerance $1/2$ and measure the fourth exactly. At $y=(1/2,1/2,1/2,1)$ the first three currents are nonnegative and sum to one. They fill a triangle whose vertices are the three coordinate unit vectors. The last coordinate is fixed at one.

A conservative estimate $(1/2,1/2,1/2,3/2)$ covers the triangle at radius $1/2$, the half-width lower bound. Its last coordinate absorbs the excess needed for balance. A feasible estimate has $z_1+z_2+z_3\le1$, so at least one of the three entries is at most $1/3$. The vertex with a one in that position forces error at least $2/3$. The feasible estimate $(1/3,1/3,1/3,1)$ attains the bound.

Theorem~\ref{gap} below proves that both local values are also the global risks. Compare them with the uniform case from Theorem~\ref{main}.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Fourth tolerance & $R_{\R^4}$ & $R_X$ & $R_K$ & $R_K-R_X$\\
\midrule
$1/2$ & $1/2$ & $3/4$ & $3/4$ & $0$\\
$0$ & $1/2$ & $1/2$ & $2/3$ & $1/6$\\
\bottomrule
\end{tabular}
\end{center}
Better information reduces both constrained errors, but the conservative error falls farther. A larger penalty can therefore accompany a more accurate feasible estimate.

\subsection{Two further tests of the output rule}

Consider three parallel edges with the same reference direction, $u=(1,1,1/2)$, sensing the first two to accuracy $2/5$. At $y=(-3/5,1/10)$ the first two intervals are $[-1,-1/5]$ and $[-3/10,1/2]$. The third current is the negative sum and lies in $[-1/2,1/2]$. Its actual range is $[-3/10,1/2]$. In the reversed orientation the three maxima are $1,3/10,3/10$, giving $8/15$. The global ambient error is $1/2$. To bound the global three-edge term, choose the state maximizing the third signed coordinate. Each of the other two coordinates can increase by at most $4/5$. Equation~\eqref{identity} gives $W\le8/15$, while smaller subsets contribute at most $1/2$. Consequently the global ratio is $16/15$. This example separates both constrained decoders from ambient recovery. It does not separate $X$ from $K$.

For a second separation, increase the fourth capacity. Take four parallel edges with $x_1+x_2+x_3=x_4$ and $u=(1,1,1,2)$. Sense every edge, the first three to accuracy $1/4$ and the last exactly. The largest compatible perturbation is $(1/4,-1/4,0,0)$, so the ambient error is $1/4$. All states sharing an observation have the same $x_4$, so \eqref{identity} for the full bond gives $4W\le2\cdot\frac12$ and $R_X=1/4$ as well. The states $(1,\frac12,\frac12,2)$, $(\frac12,1,\frac12,2)$ and $(\frac12,\frac12,1,2)$ share one observation. A feasible output has $z_1+z_2+z_3\le2$, forcing error at least $1/3$. The clipped tests of Theorem~\ref{local} give $R_K=1/3$ exactly. Here conservation alone costs nothing, and the whole loss comes from respecting capacity.

\subsection{Exact curves for three designs}
\begin{thm}[Exact cost of respecting the box]\label{gap}
Write $x_1+x_2+x_3=w x_4$ with capacities $(1,1,1,u)$. Give the first three readings tolerance $\delta$. In the graph rows the fourth reading is exact. In the matrix row it has tolerance $\delta$. The following are global minimax errors.
\[
\begin{array}{lccccc}
 &w&u&\text{range}&R_Y&R_K\\ \hline
\text{parallel edges}&1&1&0\le\delta\le1/2&\delta&4\delta/3\\
\text{parallel edges}&1&2&0\le\delta\le1/4&\delta&4\delta/3\\
\text{matrix}&2&1&0\le\delta\le1/4&6\delta/5&4\delta/3
\end{array}
\]
\end{thm}
\begin{proof}
For the graph, opposite perturbations $\pm(\delta,-\delta,0,0)$ force $\delta$. Each nonempty fiber has constant fourth coordinate. Its two-sided interval test without capacities has single-coordinate cost at most $\delta$. For either orientation of the four-term relation, evaluate the signed sum of maxima against a state attaining the first maximum. The fourth term has no slack, and the other two contribute at most $4\delta$ together. Division by four proves the matching bound.

For the matrix, Proposition~\ref{hyper} gives $J=3/5$. Its diameter-one witnesses have entries of magnitude at most $3/5$ by construction. Multiplying by $2\delta$ fits the box and yields a common reading at the coordinate midranges. This proves both inequalities for $R_Y$.

For feasible centers, any conflicting pair costs at most $\delta$. A four-term certificate with at most three covering terms costs at most $(1-1/3)2\delta$ by the largest-weight argument. With all four covering terms the preceding conservative estimates apply. For the converse put
\[
 H=(wu+4\delta)/3,\qquad L=H-2\delta.
\]
The three permutations of $(H,L,L)$ with fourth coordinate $u$ are admissible throughout the stated ranges. Indeed $H\le1$, $L=(wu-2\delta)/3\ge0$ and $H+2L=wu$. They share readings $H-\delta$ on the first three coordinates and $u$ on the last. Every feasible center satisfies $3(H-r)\le w z_4\le wu$, proving the claim.
\end{proof}

\begin{cor}[All noise levels]\label{allnoise}
In each row of Theorem~\ref{gap}, set $c=1$ for a graph and $c=6/5$ for the matrix. For every $\delta\ge0$,
\[
 R_Y=\min(1,c\delta),\qquad
 R_K=\max\left\{R_Y,\ \min\left(\frac{4\delta}{3},\frac{3-wu}{3}\right)\right\}.
\]
\end{cor}
\begin{proof}
For the graph, put $a=\min(1,\delta)$. Opposite perturbations on two noisy edges attain $a$. The exact fourth reading fixes that coordinate throughout a fiber. Evaluating the full sum at a maximizer of a noisy term leaves two differences of at most $2a$ each. Thus $R_Y=a$, even when the fourth capacity is two. For the matrix, multiply the diameter-one witnesses by $\min(2\delta,5/3)$. Together with the zero decoder and the preceding bounds for centers in the subspace this proves the first formula.

For feasible centers examine both signs of the unique relation. In either orientation, at most two covering terms cost at most $\delta$. With three covering terms including the fourth coordinate, the matrix weights are $1,1,2$, so the largest is half the covering weight. In the graph case one of the three readings is exact. Evaluating at a maximizer of one noisy term leaves slack at most $2\delta$ in total. Thus neither case exceeds $\delta$. With only the first three covering terms, their signed maxima sum to at most three, and the fourth capacity subtracts $wu$. Division by three gives the additional cap $(3-wu)/3$. For the graph, the width estimates for noisy entries use $2\min(1,\delta)$, so the proper selections involving the exact edge or at most two covering terms cost at most $\min(1,\delta)$. For the matrix the zero decoder handles $c\delta\ge1$ because all capacities are one.

For the lower bound reuse the three states at noise $\min(\delta,(3-wu)/4)$. They remain compatible at the larger tolerance. This proves the second formula.
\end{proof}

Consequently the additive penalty rises, then declines to zero at $\delta=(3-wu)/(3c)$. For the equal-capacity graph its peak is $1/6$ at $\delta=1/2$. Equal capacities suffice because one edge is sensed exactly. This does not contradict the common-tolerance graph theorem.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(382,155)%
\small%
\put(25,145){\makebox(150,9){\textbf{Worst-case error}}}%
\put(227,145){\makebox(150,9){\textbf{Additional error from capacity}}}%
\linethickness{0.4pt}%
\put(25,30){\line(1,0){150}}\put(25,30){\line(0,1){105}}%
\put(227,30){\line(1,0){150}}\put(227,30){\line(0,1){105}}%
\put(20,30){\makebox(0,0)[r]{$0$}}\put(20,80){\makebox(0,0)[r]{$1/2$}}%
\put(20,130){\makebox(0,0)[r]{$1$}}%
\put(222,30){\makebox(0,0)[r]{$0$}}\put(222,130){\makebox(0,0)[r]{$1/6$}}%
\put(100,17){\makebox(0,0){$1/2$}}\put(175,17){\makebox(0,0){$1$}}%
\put(302,17){\makebox(0,0){$1/2$}}\put(327,17){\makebox(0,0){$2/3$}}%
\put(377,17){\makebox(0,0){$1$}}%
\put(100,1){\makebox(0,0){Tolerance $\delta$}}\put(302,1){\makebox(0,0){Tolerance $\delta$}}%
{\color{gray}\qbezier[22](100,30)(100,63.33)(100,96.67)%
\qbezier[29](302,30)(302,80)(302,130)%
\qbezier[21](227,130)(264.5,130)(302,130)}%
{\color{sea}\linethickness{1.6pt}%
\qbezier(25,30)(62.5,63.33)(100,96.67)%
\put(100,96.67){\line(1,0){25}}\qbezier(125,96.67)(150,113.33)(175,130)%
\put(62,87){\makebox(0,0){$R_K$}}}%
{\color{ink}\linethickness{1.05pt}%
\qbezier[52](25,30)(100,80)(175,130)%
\put(113,73){\makebox(0,0){$R_X$}}}%
{\color{rust}\linethickness{1.6pt}%
\qbezier(227,30)(264.5,80)(302,130)\qbezier(302,130)(314.5,80)(327,30)%
\put(327,30){\line(1,0){50}}\put(302,130){\circle*{4}}%
\put(348,81){\makebox(0,0){$R_K-R_X$}}}%
\end{picture}
\caption{Four unit-capacity parallel edges with the fourth reading exact. The feasible error (solid) reaches $2/3$ at $\delta=1/2$. The conservative error (dotted) catches up at $\delta=2/3$. The right panel uses a finer vertical scale. Both curves are exact on the range shown.}\label{fig:gap}
\end{figure}

\section{The capacity penalty in general coordinate spaces}\label{penalty}
The conditional radius in \eqref{casini} describes one output set at a time. To compare two output sets we must account for the possibility that different readings maximize their errors. Related work on self-Jung constants \cite[Sec.~4]{MP} asks for centers in the set being enclosed. Here $F_y\subseteq K\subseteq Y$ and we compare the last two center sets. A point of $F_y$ always achieves error at most its diameter, so $R_K\le 2R_Y$. We seek the exact excess and the best graph-dependent upper factor.

\subsection{An exact test in any finite coordinate image}
Take a nonempty coordinate index set and a linear subspace $Y\subseteq\R^N$. Use Section~\ref{model}'s definitions with $Y$ replacing $X$. Write $a$ for a nonzero vector in $Y^\perp$ of minimal support $C$, up to positive scale, and include both orientations. Set $w_i=|a_i|$, $s_i=\operatorname{sgn}(a_i)$ on $C$, $W_T=\sum_{i\in T}w_i$, and $U_T=\sum_{i\in T}w_i u_i$. Let $A_*$ be the maximum norm of a point in $K$ satisfying $|x_i|\le\delta_i$ on measured coordinates. Define, for $\varnothing\ne T\subseteq C$,
\[
 L(a,T)=\max_{y,\ x^i\in F_y,\ i\in T}
 \frac{\sum_{i\in T} a_i x^i_i-U_{C\setminus T}}{W_T}.
\]
This is one linear program per oriented subset. The states may differ but must share observations. In all maxima below a missing family contributes zero. We use $t_+=\max(t,0)$. A \emph{mixed} test has both covering terms and capacity terms, so $\varnothing\ne T\subsetneq C$.

\begin{thm}[Penalty criterion]\label{mixed}
Put $B=\max\{A_*,\max_a L(a,C)\}$ and $M=\max_{a,\varnothing\ne T\subsetneq C}L(a,T)$. Then
\[
 R_Y=B,\qquad R_K=\max(B,M),\qquad R_K-R_Y=(M-B)_+.
\]
In particular, a positive global penalty requires a mixed certificate exceeding the best conservative error across \emph{all} observations.
\end{thm}
\begin{proof}
For one fiber write $H_i=\max_{x\in F_y}s_i x_i$. The signed lower bound on a center is $H_i-r$ or, when capacities apply, $\max(H_i-r,-u_i)$. Opposite bounds on one coordinate are compatible precisely at half-width or above, since the fiber is in the box. For different coordinates the finite alternative from Section~\ref{regular} gives a minimal positive dependence of signed rows. Its coefficients are proportional to $w_i$ for a minimal-support annihilator. Conversely each such dependence gives a necessary inequality. A singleton zero row contributes no positive obstruction. Expanding the clipped sum selects a covering subset $T$ and capacity terms on its complement. The empty choice is automatic. Without clipping only $T=C$ occurs. Maximizing over fibers gives the joint programs, since each signed maximum is attained. The global half-width is $A_*$ by taking half-differences of compatible states and conversely using opposite states at observation zero. Compactness gives all maxima. Subtraction proves the claim.
\end{proof}

The order of maximization matters. A reading with $\rho_K(F_y)>\rho_Y(F_y)$ need not increase global risk if another reading already forces a larger conservative error. Computing the worst local difference instead of subtracting the two global optima would answer a different question.

\subsection{A sharp ratio for graphs and unimodular images}
\begin{thm}[Largest-circuit penalty]\label{ratio}
Suppose every minimal relation has equal absolute coefficients on its support, as for a totally unimodular parametrization. Let $k$ be at least two and bound every support size. Set $p=\lfloor k/2\rfloor+1$. Then
\[
 \boxed{R_K\le (2-2/p)R_Y.}
\]
For each integer $k\ge2$ equality occurs with positive risk on $k$ parallel edges of unit capacity. In particular the optimal uniform factor tends to two.
\end{thm}
\begin{proof}
Normalize the coefficients to unit magnitude. For $m=|T|$ evaluate the signed relation at a state attaining any one selected maximum. The other selected coordinates contribute at most the fiber diameter each, and each capacity term contributes at most zero after subtraction. Thus the score is at most $2(1-1/m)R_Y$. Also $H_j\ge-u_j$, so replacing all capacity terms by covering maxima increases the numerator weakly. The full numerator is at most $|C|R_Y$. Combining the estimates gives the two competing bounds
\[
 L(a,T)\le\min\left\{2-\frac{2}{m},\frac{k}{m}\right\}R_Y .
\]
The first bound increases with $m$, while the second decreases. It suffices to compare consecutive integers near their crossing. For $m\le p$ use the first term. For $m\ge p+1$ use $k\le2p-1$ and $(2p-1)/(p+1)\le 2-2/p$ for $p\ge2$. Equal magnitudes in the TU case follow by extending a circuit deletion to a basis and using determinant ratios.

Orient all $k$ parallel edges in the same direction. Give $p$ coordinates tolerance $\epsilon=(2p-k)/(2(p-1))$ and read the others exactly. Opposite perturbations on two noisy edges force $\epsilon$. The full sum of signed maxima is at most $2(p-1)\epsilon$ by evaluation at one noisy extremizer. Since $2(p-1)\le k$, the conservative optimum is $\epsilon$. Set the exact coordinates to $-1$. On the noisy coordinates take all permutations of one entry $1$ and $p-1$ entries $1-2\epsilon$. These sum to $k-p$, lie in the unit box and share noisy readings $1-\epsilon$. Any feasible center of error $r$ has noisy sum at least $p(1-r)$ and at most $k-p$. Hence $r\ge (2-2/p)\epsilon$.
\end{proof}
Thus graphs with largest bond at most three never incur this penalty, even with unequal capacities and partial sensing. For a particular graph the bound need not be attained by a prescribed sensing design.

\paragraph{Why the bound need not be sharp on a given graph.}\label{kfour}
The complete graph $K_4$ and the four parallel edges of Section~\ref{pair} both have largest bond size four. Yet on $K_4$ we have
\[
  \rho_K(F)=\rho_X(F)\qquad\text{for every nonempty compact }F\subseteq K .
\]
To see this, apply Theorem~\ref{local}. A proper subset of at most two edges contributes at most half the diameter by \eqref{identity}. Only a three-edge selection from a four-edge bond remains. Such a bond separates two vertices from two others. On the outward shore call the vertices $v,w$. Label the two crossings from $v$ by $1,2$ and those from $w$ by $3,4$, with $4$ omitted. Give all crossings the outward sign and orient the internal edge $e$ from $v$ to $w$. Denote maxima in these directions by $H_j$.

Balance at $w$ gives $x_e=x_3+x_4$. At a state attaining $H_3$ this gives $H_e\ge H_3-u_4$. Consequently
\[
 \frac{H_1+H_2+H_3-u_4}{3}
 \le \frac{H_1+H_2+H_e}{3}\le \rho_X(F).
\]
The last term is the full bond test at $v$. Every potential extra constraint is already covered, including when some capacities vanish. This also proves equality of the global risks. The internal edge supplies a balance equation that the parallel graph lacks.

\subsection{One relation admits a closed formula}
Suppose $Y=\ker a$ for a nonzero row $a$. Change signs on its support to make coefficients positive. Put $U=U_C$, $d_i=\min(u_i,\delta_i)$ on measured coordinates and $d_i=u_i$ elsewhere. Define $q_i=2w_i d_i$ on $C$.
\begin{thm}[Hyperplane formula]\label{one}
For nonempty $T\subseteq C$,
\[
 [L(a,T)]_+=
 \frac{\left[\min\left\{2U_T-U,\ \sum_{i\in T}q_i-\max_{i\in T}q_i\right\}\right]_+}{W_T}.
\]
The same expression holds for the reverse orientation. In Theorem~\ref{mixed} use
\[
 A_*=\max\left\{\max_{i\notin C}d_i,\ 
 \max_{i\in C}\min\left(d_i,\frac{\sum_{j\in C\setminus\{i\}}w_j d_j}{w_i}\right)\right\}.
\]
\end{thm}
\begin{proof}
A prescribed perturbation in one coordinate can be balanced precisely up to the total available opposite perturbation in the others, by summing intervals. This proves the expression for $A_*$. In weighted coordinates $v_i=w_ix_i$ the balance law is $\sum v_i=0$. The numerator cannot exceed $2U_T-U$ by capacities. Evaluating at a maximizer of the selected coordinate with largest $q_i$ bounds it by the sum of the other widths. These give the upper estimate.

Let $S>0$ be the smaller bound. There are at least two selected coordinates. Choose $\lambda$ between zero and the second largest selected width such that
\[
 \sum_{i\in T}\min(q_i,\lambda)-\lambda=S.
\]
The continuous left side runs from zero to the width bound. The second largest width is at most $U$, since two coordinates of that width require total capacity at least that width. Put $h_i=\min(q_i,\lambda)$. Choose $b_i\in[h_i,2w_i u_i]$ summing to $U+S$. This is possible since $\sum h_i=S+\lambda\le S+U\le2U_T$. Set selected peaks to $b_i-w_i u_i$ and outside coordinates to $-w_i u_i$ on $C\setminus T$. The total is $S$. For each selected peak keep it fixed and lower the others by amounts in $[0,h_j]$ totaling $S$, possible because $\sum_{j\ne i}h_j\ge S$. Each resulting state balances, respects capacity and leaves its designated peak intact. Widths are at most $q_i$, so coordinate midranges supply common readings after undoing the scaling. Set unused coordinates to zero. This proves the positive-part formula.
\end{proof}
The construction depends on a single balance law. In higher codimension, additional equations can prevent the simultaneous realization of the selected peaks. For example, duplicate all three coordinates of the plane $x_1+x_2+x_3=0$. Give the first three coordinates unit tolerance and the copies zero tolerance, all with unit capacity. Every fiber is a singleton, although the original three rows still form a circuit. Applying the one-relation expression to those rows in isolation would give a full score of $1$. The joint programs in Theorem~\ref{mixed} retain those equations.

\subsection{What is classical about the extremizer?}
For a bounded closed convex set $M$ of positive diameter let $r_M(M)$ be its self-radius and $r(M)$ its radius in the ambient normed space. The quotient $r_M(M)/r(M)$ is the object behind Arestov's constant $\gamma$ \cite[Sec.~17]{AT}. Berdyshev \cite[pp.~98--99]{Ber} computed the self-radius divided by diameter in $\ell_\infty^p$ for $p\ge2$ and characterized normalized extremal sets for $p\ge3$. The classification allows sets larger than the simplex. See also \cite[Sec.~17, Theorem~17.1 and Corollary~17.1]{AT}. Since $r(M)=\diam M/2$ there, his result gives
\[
 \gamma(\ell_\infty^p)=2(p-1)/p,\qquad p\ge2.
\]
This is exactly the number in Theorem~\ref{ratio}. It also gives the same simplex. Subtract the mean of the noisy block in the parallel-edge construction and divide by $2\epsilon(p-1)/p$. The resulting vectors have one entry $1$ and all other entries $-1/(p-1)$, the all-positive sign choice of Berdyshev's construction.

There is a direct reduction for the first of our two bounds. Project the fiber onto the $m\ge2$ selected signed coordinates. Its self-center lies in this projection. Lift it to any state in the fiber and evaluate the mixed certificate there. The unselected terms contribute at most zero, so the score is at most the projected self-radius, hence at most $(2-2/m)R_Y$. For $m=1$ the score is nonpositive. The remaining bound $k/m$ uses the full relation. The selected dimension is a variable in this comparison, rather than the dimension of the entire circulation space. Its optimal integer value and the realization under a common observation constitute the narrower priority question.

\paragraph{Equality test for the capacity penalty.}\label{equality}
Suppose $k\ge4$, $R=R_Y>0$, and retain the equal-weight assumptions of Theorem~\ref{ratio}. Write $p=\lfloor k/2\rfloor+1$, $\beta=2-2/p$ and $H_i=\max_{x\in F_y}s_i x_i$ at the reading in question. Then $R_K=\beta R$ if and only if there are one observation, an oriented circuit $C$, a selected set $T$ of size $p$, and states $x^i$ in that fiber attaining the selected signed maxima $H_i$ such that
\[
 H_j-s_jx^i_j=2R\quad(j\in T\setminus\{i\}),\qquad
 s_jx^i_j=-u_j\quad(j\in C\setminus T)
\]
for every $i\in T$. Necessarily $|C|\ge 2p-2$ and the global ambient risk is $R$.

Indeed, define
\[
 \eta=\max\{2-2/(p-1),\ k/(p+1)\}<\beta .
\]
Any score above $\eta R$ must have exactly $p$ covering terms by the two bounds. For such a score $L$ evaluated at its maximizing observation, the balance identity gives for each $i\in T$
\[
 p(\beta R-L)=
 \sum_{j\in T\setminus\{i\}}(2R-H_j+s_jx^i_j)
 +\sum_{j\in C\setminus T}(u_j+s_jx^i_j).
\]
All summands are nonnegative. Compactness gives a maximizing score at equality. Conversely, the displayed pattern forces this score to equal $\beta R$. The bound $|C|/p$ forces the stated support size and the observed width forces the ambient risk. The same identity bounds each individual defect by $p(\beta R-L)$ near equality. After translating the selected coordinates by their mean across the $p$ witnesses and scaling, the extremizers again give Berdyshev's simplex.

\subsection{Optimizing the sensing design for one relation}
The cardinality bound need not hold for arbitrary weights. Fix one relation with $|C|\ge2$ and $u_i>0$ on $C$. Allow the tolerance at every coordinate to vary independently, including exact readings. Coordinates outside $C$ can be measured exactly in the construction. They have equal local radii under both rules because the balance equation ignores them, so including their error cannot increase the ratio. If some tolerances are fixed, the formula below gives an upper bound that need not be attained. Casini, Garulli and Vicino \cite{CGV} choose an input to minimize one global identification error. We vary coordinate tolerances to maximize the ratio of two optimal errors. Use $W=W_C$, $U=U_C$, and $w_T^*=\max_{i\in T} w_i$.
\begin{prop}[Weighted design formula]\label{design}
The largest attainable ratio $R_K/R_Y$ among designs with $R_Y>0$ equals
\[
 \max\left\{1,\ \max_{\varnothing\ne T\subsetneq C,\ 2U_T>U}
 \min\left(2-\frac{2w_T^*}{W_T},\frac{W}{W_T}\right)\right\}.
\]
\end{prop}
\begin{proof}
Only sets with $2U_T>U$ can contribute positively by Theorem~\ref{one}. Evaluate at a maximizer of a heaviest selected coordinate. Write $N$ for the selected numerator. Each other term can differ from its peak by at most $2R_Y$, while the capacity terms have nonpositive residual. This gives $N\le 2(W_T-w_T^*)R_Y$. Replacing capacity terms by covering maxima bounds $N$ by the full numerator at the same reading, hence by $W R_Y$. Divide both inequalities by $W_T R_Y$.

If the displayed answer is one, positive risk is possible by allowing small opposite weighted perturbations on two coordinates. Otherwise select a maximizing $T$. Then $2w_T^*<W_T$. Choose a common tolerance $e>0$ on $T$ below all selected capacities with $2e(W_T-w_T^*)\le2U_T-U$. Read every other coordinate exactly. The perturbation radius is $e$ because a heaviest selected perturbation can be balanced by the remaining selected coordinates. Theorem~\ref{one} gives the selected numerator $D=2e(W_T-w_T^*)$, while the full numerator is also $D$ since $2U_T-U\le U$. Thus $R_Y=\max(e,D/W)$ and $R_K\ge D/W_T$. Their quotient meets the upper bound.
\end{proof}

\paragraph{Zero capacities and a correction.}\label{zero}
A coordinate of zero capacity can still carry a conservative estimate. Deleting it from the output space changes the problem. For four unit weights and $u=(1,1,1,0)$ take $\delta=(e,e,e,0)$ with $e=3/8$. The three permutations of $(4e/3,-2e/3,-2e/3)$ extended by zero share the reading $(e/3,e/3,e/3,0)$. Their diameter is $2e$. A feasible center must have fourth coordinate zero and therefore at least one nonpositive coordinate among the first three. Its error is at least $4e/3$. The conservative center $(e/3,e/3,e/3,-e)$ covers these witnesses at error $e$. Globally the ambient radius is $e$ and the full threshold numerator is $4e$ by Theorem~\ref{one}. Hence $R_Y=e$, and Theorem~\ref{ratio} gives $R_K=4e/3$. Draft 0.7 incorrectly assigned ratio one by restricting both outputs to the smaller space.

More generally, for nonnegative capacities with at least two positive capacities on the relation, retain $W$ over the entire support but restrict the inner maximum in Proposition~\ref{design} to subsets of the positive-capacity coordinates. Indeed, dropping a zero-capacity index from a selected subset preserves the numerator, since its signed maximum and capacity both vanish. It decreases the denominator, so no positive mixed score is lost. The full conservative denominator remains unchanged. The construction requires positive capacity only on selected coordinates and works verbatim with exact readings elsewhere. A selection equal to the full relation contributes at most one. With fewer than two active coordinates the relation alone admits no positive risk.

\paragraph{A test that separates the two output spaces.}
Keep three active coordinates of unit weight and unit capacity. Add any nonempty finite set of coordinates of zero capacity and positive weights totaling $M$. Give the active coordinates common tolerance $e\ge0$. The readings on the remaining coordinates have no effect on compatible state sets. Write $a=\min(e,1)$ and $P=\min(3,4a)$. Then
\[
 R_Y=\max\{a,P/(3+M)\},\qquad R_K=P/3.
\]
Indeed opposite perturbations on two active coordinates attain $a$. The full numerator in Theorem~\ref{one} is $P$, since only three widths are nonzero. For feasible outputs the inactive coordinates vanish. The three-coordinate relation has full numerator $P$ and every proper selection uses at most two terms, giving score at most $a$. This proves both equalities without assuming any inactive coordinate can be removed from the conservative output. When $0<e\le3/4$ the ratio is $\min\{4/3,1+M/3\}$. For $e\ge1$ both radii equal one. The transition at $M=1$ explains why a test with only unit weights can miss an incorrect dependence on total weight.

For weights $(1,1,1,1,3)$ with unit capacities, choosing the four unit-weight entries gives $3/2$, exceeding the equal-weight answer $4/3$ for $k=5$. For weights $(1,1,1,10)$ the optimal ratio changes from one at unit capacities to $4/3$ at capacities $(10,10,10,1)$. In contrast, for equal weights and positive capacities one can always take the $p$ largest capacities on the circuit. For $k\ge4$ they give a strict majority of total capacity, and realize Theorem~\ref{ratio} on that single relation. The conclusion for $k=2,3$ follows directly from the unit upper factor.

\section{What the bounds explain}\label{discussion}
\subsection{The same graph parameter plays two roles}
A bond records how many signed edge values can be coupled by one minimal conservation equation. With a common tolerance, a state maximizing one crossing can differ from the other possible states by at most twice that tolerance on each remaining crossing. The averaging in \eqref{identity} loses one term. This accounts for the factor $2(b-1)/b$. Its sharpness depends on a separate fact. Both shores can route the extremal crossing values without enlarging any coordinate range. The extremal geometry therefore occurs in an actual observation set.

The question changes when the baseline estimate already conserves flow. A full bond test then contributes to both optima. Only a proper selection of coordinates can expose an extra capacity cost. Small selections limit the number of remaining terms, while large selections make the full balance equation nearly as restrictive. The best integer compromise is $p=\lfloor b/2\rfloor+1$. This explains why bonds of size three can penalize conservation but never add a capacity penalty. It also explains why knowing $b$ alone does not predict the latter penalty on an individual graph. The $K_4$ calculation uses an additional vertex equation to rule it out completely.

\subsection{Consequences for sensing and computation}
A designer trying to reduce reconstruction error should look at the absolute feasible risk as well as the ratio. The exact fourth sensor in Section~\ref{pair} improves the feasible estimate and increases the ratio simultaneously. Proposition~\ref{design} finds the largest separation that varying the tolerances can expose. It is a diagnostic for dependence on the output rule. It does not choose an economical sensor layout or minimize the feasible risk under a budget.

At a known reading one can first find the coordinate ranges and then solve for one center. Before the reading is known, replacing each edge by its worst value over all readings discards the information that made the measurements useful. The joint programs enforce one reading across all witnesses. Their number can grow exponentially. Exact evaluation is already hard in the uniform graph case, although the local center is available by linear programming.

\subsection{Scope and open questions}
The model covers signed circulations with deterministic coordinate bounds. It makes no assumptions about typical noise, and it imposes no voltage, impedance or field equation. It therefore gives no empirical conclusion about electrical or magnetic systems. Additional physical equations change the compatible set and can invalidate a proposed witness, as the duplicated-coordinate example illustrates.

The comparison with conditional estimation explains the box geometry. The Helly and relative Jung results explain the bound for centers in the subspace and the simplex appearing in the lower bound. The features to compare in evaluating priority are the lifting of a largest bond under one observation, the comparison of two separately optimized output classes, and the design formula with weighted capacities. We make no claim of first discovery. A natural next question is to characterize the graphs on which every mixed test is dominated by full tests for every capacity vector. A second is to decide whether the most restrictive mixed test can be found efficiently on restricted graph classes.

\section{Evidence and reproducibility}\label{verification}
\paragraph{Mathematical evidence.}
The proofs above are self-contained apart from the cited standard results. The graph argument uses interval feasibility and routing. The matrix argument uses minimal dependence and a change of basis. Both produce a family of states compatible with one observation. They share this lower-bound strategy.

\paragraph{Formal evidence.}
The accompanying Lean 4.37.0 development checks the graph minimax formula, the relation between bonds and coordinate dependencies, the three noise curves, and the principal threshold and equality arguments. The ordered-field proofs express optimality by constructing a decoder at a stated radius and ruling out smaller radii. For the weighted design result the formal statement compares every admissible trial radius with the finite subset inequalities. The passage to real-valued risk ratios, the identification of signed rows with the original data, and the equivalence between the pivot test and determinant total unimodularity are explained in writing. The box-separation argument, the Helly dimension calculation and the $K_4$ comparison here are written deductions.

The archived run replayed 44 modules. Nanoda and Con-Ron accepted the same export containing 48 named theorem roots. The checks used only propositional extensionality, classical choice and quotient soundness as axioms. The supplement identifies the precise statements and assumptions. These checks do not establish historical priority or certify every sentence in this article.

\paragraph{Computational evidence.}
A binary enumeration compared minimal supports against cuts on all 729 labeled four-vertex multigraphs with multiplicities at most two. All 3,268 supports agreed. A separate exact enumeration checked 2,033 selected designs using 108,999 vertices counted with repetitions. The joint linear programs reproduced the three noise curves in 378 comparisons and the one-relation thresholds in 4,817 comparisons. Maximum absolute discrepancies were below $2.3\cdot10^{-15}$ in both batches. These programs share the support reduction with the proofs. They test the formulas downstream of that reduction.

For the $K_4$ comparison, we checked the incidence identities for all 24 oriented four-edge tests with one crossing omitted. We then optimized the two centers directly, without enumerating bonds. On 240 seeded compatible fibers their radii differed by at most $3.34\cdot 10^{-16}$. The same program returned $1/2$ and $2/3$ for the four parallel edges in Section~\ref{pair}. These finite tests check the implementation. The proof in Section~6.2 covers all fibers.

A further 100 seeded weighted systems gave 47 strict design penalties. The subset prediction was attained in each system within numerical tolerance, and a second random design in each system respected the predicted bound. These examples deliberately include zero capacities. Their frequency of strict penalties has no statistical interpretation for real networks. The supplement provides scripts, tolerances, logs and the correction to the earlier zero-capacity claim.

\paragraph{Authorship and disclosure.}
The manuscript and code were primarily AI-generated under the author's direction. Google Co-Scientist contributed candidate results and examples. OpenAI systems contributed derivations, computational checks, the graph and ordered-field formalizations, and exposition. Anthropic's Claude contributed the real-matrix formalization, the hyperplane calculation and counterexamples. The real-matrix development is separate from the archived ordered-field replay. A human has checked and understood some, but not all, of this work. Independent mathematical review remains pending.

\clearpage
\phantomsection
\end{document}